\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp hyperuniformity and joint local limits for hierarchical Coulomb gases}}
\definecolor{ink}{HTML}{1A2D44}
\definecolor{sea}{HTML}{105F63}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\D}{\mathcal D}

\newcommand{\V}{\operatorname{Var}}
\newcommand{\co}{\operatorname{Cov}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\ind}{\mathbf1}

\newcommand{\eps}{\varepsilon}
\newcommand{\pair}[1]{\tbinom{#1}{2}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\NN}{\mathcal N}
\DeclareMathOperator{\rank}{rank}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\title[Hyperuniformity of hierarchical Coulomb gases]{Sharp hyperuniformity and joint local limits for hierarchical Coulomb gases}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\begin{document}
\begin{abstract}
Hierarchical Coulomb gases have sharp surface-order number variance $\asymp n^{1-1/d}$ in every dimension $d\ge2$ on compactly contained $C^1$ domains, for finite level penalties bounded away from zero. For any fixed family of such domains with pairwise surface-null boundary intersections we prove a multivariate local central limit theorem with error $O(n^{-(1-1/d)/2})$ after normalization. Their individually standardized counts converge to independent normals even for overlapping domains. These surface-scale variance and Gaussian limit results answer questions of Ganguly and Sarkar for the stated domains. For arbitrary finite families we identify the Gaussian approximation with the current covariance. Penalizing pairs in common dyadic cells at every scale gives a real stable generating polynomial for the occupations of every finite measurable partition. Consequently the number in any region has the law of a sum of independent Bernoulli variables. When the level penalties tend to infinity, for balls in dimensions $d\ge3$ the variance after division by $n^{1-1/d}$ is a nonconstant periodic function of $\log_{2^d}n$, up to an error tending to zero. Thus normalization by a pure power misses a persistent oscillation.

For independent choices with different laws we characterize stability under every choice of tree penalties by a rank condition on each split. A compatible orientation of the tree then gives a counting algorithm with one integer per edge. It computes the entire collision distribution on bounded-degree trees and also accepts signed local weights. For ordinary collisions with uniform mean occupancy, identical uniform rows uniquely minimize the partition function at every strictly repulsive finite temperature, without a rank assumption.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt

\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.22\textwidth}>{\raggedright\arraybackslash}X>{\raggedleft\arraybackslash}p{.14\textwidth}@{}}
\toprule
\textbf{Setting} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule
Smooth regions & Sharp hyperuniformity, joint local limit and asymptotic independence & \ref{th:surface}, \ref{th:joint}\\
Different row laws & Necessary and sufficient rank test, exact contraction for bounded vertex degree & \ref{sec:rank} \\
Pair interactions & All-temperature stability characterizes tree distances after a change of one-particle weights & \ref{sec:metric}\\
Arithmetic counts & Rational distribution of Vandermonde valuations and finite counts at every precision & \ref{sec:arithmetic}\\
Hierarchical gases & Bernoulli representation, quantitative Gaussian limits and sharp variance bounds & \ref{sec:gas}--\ref{sec:haar}\\
Curved boundaries & The variance as a function of the scale, including all subsequential normal laws for balls & \ref{sec:phase}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Two counting questions}\label{sec:intro}
Let $N_S$ be the number of entries of a word that lie in $S$. The identity
\begin{equation}\label{eq:collision}
  2\sum_{S\in\mathcal P}\pair{N_S}=\sum_{S\in\mathcal P}N_S^2-n
\end{equation}
turns a quadratic level into a count of pairs whenever $\mathcal P$ is a partition and the word has length $n$. We use the same operation on successive partitions. It suffices to keep the number entering a part whenever all entries arriving there have the same conditional law inside it. The first question is when this property follows from stability. The second is what it implies about the number of points in a region when the partitions continue indefinitely.

\medskip

\subsection{The fluctuation problem}
Let $b=2^d$ and let $\D_j$ consist of the half-open dyadic cubes of side $2^{-j}$ in $[0,1)^d$. With Lebesgue product measure as reference, give $n$ labelled points density proportional to
\begin{equation}\label{eq:law}
  \exp\left(-\sum_{j\ge1}\lambda_j\sum_{D\in\D_j}\pair{N_D}\right).
\end{equation}
A pair first separating at level $k$ pays $\sum_{j<k}\lambda_j$. The usual logarithmic model in dimensions one and two has $\lambda_j=\beta$. In dimension $d\ge3$, write $a=2^{d-2}$ and take $\lambda_j=2\beta(a-1)a^{j-1}$. This is the ordered-pair convention of Ganguly and Sarkar \cite[(2.1)]{GS}, since the resulting pair cost is $2\beta(a^{k-1}-1)$. The removed constant affects only the partition function.

\begin{thm}\label{th:surface}
Suppose $d\ge2$ and $\inf_j\lambda_j>0$, with every $\lambda_j$ finite. For a nonempty domain $U$ compactly contained in the open unit cube with $C^1$ boundary, put $\sigma_n^2=\V N_U$ and $\gamma=1-1/d$. Then
\[
  \sigma_n^2\asymp n^\gamma,\qquad
  \sup_{k\in\mathbb Z}\left|\sigma_n\PP(N_U=k)-
  \varphi\left(\frac{k-n|U|}{\sigma_n}\right)\right|=O(\sigma_n^{-1}),
\]
where $\varphi$ is the standard normal density. The Kolmogorov error after standardization is $O(\sigma_n^{-1})$. The same orders hold for a translate of $rU$ contained in the cube, with $n$ replaced in the rates by $nr^d\to\infty$, uniformly in the translation.
\end{thm}

Chatterjee \cite[Theorems 1.1, 1.2, 1.6 and 1.7]{Ch} obtained the surface exponent up to logarithms in dimensions two and three. Ganguly and Sarkar \cite[Theorems 1 and 2]{GS} obtained an upper bound with $(\log n)^{13}$ in dimensions $d\ge3$ and $(\log n)^{12}$ for a dyadic cube. Section 3.1 of their paper asks for the sharp variance and a central limit theorem on the surface fluctuation scale. Theorem~\ref{th:surface} answers both questions for these domains. Theorem~\ref{th:joint} gives a joint local limit. A common refinement establishes stability for disjoint atoms. For overlapping sets one must then take linear combinations, and a local limit also requires control at frequencies far from zero. The choice of normalizer matters even for a ball.

\begin{thm}\label{th:two}
Let $d\ge3$ and $\lambda_j\to\infty$ in \eqref{eq:law}. For any fixed ball $U$ compactly contained in the cube there is an explicit $S(U)>0$ such that
\[
 \lim_{m\to\infty}\frac{\V N_U}{n^\gamma}=
 S(U)\begin{cases}
 1 & n=b^m,\\
 2^{1/d}(2b-3)/(2b-2) & n=2b^m.
 \end{cases}
\]
The two centered laws divided by $n^{\gamma/2}$ converge to normals with these distinct variances. Theorem~\ref{th:phase} gives the full profile.
\end{thm}

Nishry and Yakir \cite[Theorem 1]{NY} study larger deviations for the planar logarithmic model. Our estimates concern the central and local limits and include a moderate deviation range. The proof uses stability before any conditioning on ground states.

\subsection{The finite question}
Let $A=(A_{ic})$ have $n$ nonzero nonnegative rows and a column for each leaf $c$ of a finite tree. For each edge $e$ choose either of its two sides $S_e$, viewed as a set of leaves. For $x=(x_1,\dots,x_n)$ put $N_S(x)=\#\{i:x_i\in S\}$. Consider
\begin{equation}\label{eq:pa}
 P_{\mathbf q}(z)=
 \sum_x\prod_{i=1}^n A_{i,x_i}z_{x_i}
 \prod_e q_e^{\pair{N_{S_e}(x)}},\qquad 0<q_e\le1 .
\end{equation}
A real polynomial is \emph{stable} if it is nonzero whenever all variables have positive imaginary part. A row crosses a split if its support meets both sides.

\begin{thm}\label{th:rank}
The polynomial \eqref{eq:pa} is stable for every $\mathbf q$ if and only if, for every edge split $S\mid S^c$, the crossing rows $I$ satisfy
\begin{equation}\label{eq:rank}
 \min\{\rank A[I,S],\,\rank A[I,S^c]\}\le1 .
\end{equation}
Equivalently, the polynomial is Lorentzian for every $\mathbf q$. In this latter test one may even ask for all positive log-concave edge tables. The criterion uses the given rows, without deletion or individual perturbation. Under \eqref{eq:rank}, arbitrary rational-valued functions of the counts presented as tables can replace the edge factors for evaluation. With rational input and a tree of bounded degree, the sum is computable in polynomial bit time. One can return the joint histogram of any fixed number of additive integer scores of polynomial total range.
\end{thm}

Here the last assertion means a sum of scores read from the edge tables, with optional leaf scores. Signed table entries are allowed for counting. The nonnegative row hypothesis is used in testing stability and constructing the conditional distributions.

\section{One coordinate at a time}\label{sec:rank}
For a single variable $z$, write $D_q z^k=q^{\pair k}z^k$. We give the short stability argument to identify the role of the quadratic exponent.

\begin{lem}\label{lem:one}
If $0<q\le1$, applying $D_q$ in any one variable preserves stability.
\end{lem}
\begin{proof}
The Jensen polynomial $J_m(x)=\sum_{k=0}^m\binom mk q^{\pair k}x^k$ satisfies
$J_{m+1}(x)=J_m(x)+xJ_m(qx)$. For $0<q<1$, the roots $r_i$ of $J_m(-t)$ are positive and ordered with $r_i/q<r_{i+1}$. This holds for $m=1$. At $r_i$ and $r_i/q$ the polynomial $J_{m+1}(-t)$ has sign $(-1)^i$. There is a root in $(0,r_1)$, in every $(r_i/q,r_{i+1})$, and beyond $r_m/q$. These exhaust the degree and retain the separation.

Write $J_m(x)=\prod_{\ell=1}^m(1+u_\ell x)$ with $u_\ell>0$. Polarize the chosen variable to degree $m$ by replacing $z^k$ with $e_k(z_1,\ldots,z_m)/\binom mk$, where $e_k$ is elementary symmetric. The Grace--Walsh--Szeg\H{o} theorem \cite[Theorem 1.1]{BB} preserves nonvanishing. Specialization $z_\ell=u_\ell z$ implements $D_q$. At $q=1$ the operator is the identity.
\end{proof}

For a split, replacing the chosen side by the other changes the exponent by an affine function of its count, since
$\pair{n-k}=\pair n-(n-1)k+\pair k$. Positive rescaling of leaf variables therefore suffices. An arbitrary sum of variables cannot be treated as a single variable unless the polynomial has suitable dependence on them.

\subsection{Necessity of the rank test}
We use three facts about homogeneous Lorentzian polynomials with nonnegative coefficients. They form a closed class, contain the real stable ones and are preserved by nonnegative linear substitutions and directional derivatives \cite[Proposition 2.2, Theorem 2.10 and Corollary 2.11]{BH}. A quadratic in this class has at most one positive Hessian eigenvalue. Assume only Lorentzianity for all the penalties in \eqref{eq:pa}.

Fix a split and set all other penalties to one. For its $r$ crossing rows write the forms as $a_i(x)+b_i(y)$ in the two groups of variables, choosing $x$ for the penalized side. Define
\[
 H_k(x,y)=[t^k]\prod_{i=1}^r(b_i(y)+t a_i(x)).
\]
Rows wholly on one side contribute $R(x)S(y)$, a product of linear forms, and shift the penalized count by $u=\deg R$. Replace $x$ by $q^{1/2-u-k}x$ and divide out the lowest power of $q$. The relative exponent at index $j$ is $(j-k)^2/2$, so $R(x)S(y)H_k(x,y)$ is Lorentzian by passage to the limit $q\downarrow0$. This is the use of a movable center for the quadratic level, motivated by the sphere sums in Zhang \cite[\S1.2]{Zhang}.

Any nonzero Lorentzian polynomial $H$ of bidegree $(a,b)$ in disjoint groups factors across the groups. For $a,b>0$, take $a-1$ derivatives in direction $(x,0)$ and $b-1$ in direction $(0,y)$ at fixed positive $x,y$. The resulting bilinear form has matrix $(a-1)!(b-1)!\,M$ with $M=(\partial_{x_i}\partial_{y_j} H(x,y))_{ij}$. Its Hessian has as many positive eigenvalues as the rank of $M$, by the singular value decomposition. Thus $M$ has rank one. Euler's identities $My=b\nabla_xH$, $x^\top M=a(\nabla_yH)^\top$, $x^\top My=abH$ give $HM=(\nabla_xH)(\nabla_yH)^\top$. All mixed derivatives of $\log H$ vanish. Integration proves the factorization, which is immediate in bidegrees with a zero entry. Applying this to $RSH_k$ gives separation of $H_k$ itself by cancellation on the positive orthant.

Suppose the $b_i$ are not proportional. Then $r\ge2$. Dividing $H_1,H_2$ by $H_0$ and using the factorizations gives
\begin{align}
 \sum_i\frac{a_i(x)}{b_i(y)} &=L(x)G(y),\label{eq:first}\\
 \frac{2H_2(x,y)}{L(x)^2H_0(y)}
 &=G(y)^2-\sum_i\frac{a_i(x)^2}{L(x)^2b_i(y)^2}.\label{eq:second}
\end{align}
Here $L$ is positive linear on the positive orthant, and the left side of \eqref{eq:second} is a product of a function of $x$ and a function of $y$.

Choose an exposed extreme ray of the cone generated by the $b_i$. There is a real $y_0$ on which precisely the forms on that ray vanish, and all others are positive. For $y=y_0+t\mathbf1$, equation \eqref{eq:first} at any fixed positive $x$ gives $G(y)=u/t+v+O(t)$ with $u,v>0$. The sum of squares in \eqref{eq:second} has no simple pole. The coefficient of $t^{-1}$ on the right is thus $2uv$, independent of $x$. By separation the entire left side is independent of $x$. On $L(x)=1$, the sum $\sum_i a_i(x)^2/b_i(y)^2$ is constant for fixed positive $y$. Differentiating twice in any direction in $\ker L$ forces every $a_i$ to vanish on that direction. All the $a_i$ are proportional, proving \eqref{eq:rank}.

\subsection{Orienting the tree}
Direct an edge towards a side on which the crossing rows have rank at most one. If both sides qualify, orient it away from a fixed internal root. A two-leaf edge may first be subdivided. Write $T_i$ for the smallest subtree spanning the support of row $i$.

\begin{lem}\label{lem:orient}
In this orientation each $T_i$ has a unique source, and every edge of $T_i$ points away from that source.
\end{lem}
\begin{proof}
If two edges of $T_i$ point into one vertex, one of them must be forced. Let $U$ be the tail side of this forced edge and $V$ the tail side of the other. These are disjoint. Row $i$ meets both. All rows crossing $U$ are proportional on $U^c$ and so meet $V$. They therefore cross $V$, and proportionality on $V^c$ forces proportionality on $U$, contradicting the forced direction. In the tree $T_i$ every indegree is at most one and their sum is $|V(T_i)|-1$.
\end{proof}

Normalize each row to mass one. Start particle $i$ at its source, choosing an outgoing branch according to the masses of its support in the branches. A singleton stays at its leaf. All particles crossing an edge $e$ have the same conditional law on its head side, by proportionality. The next choice therefore uses only $e$. Its probabilities are the masses of the outgoing branches under this conditional law. The support of any row crossing $e$ continues only through outgoing edges, by Lemma~\ref{lem:orient}.

Introduce a variable $y_e$ for the number $K_e$ passing down $e$. In topological order, multiply by the linear forms of the particles starting at the current vertex. Process each incoming variable by multiplying its $k$th power by
$q_e^{\pair{m_e+k}}$, where $m_e$ counts the rows wholly on the head side. Then replace that variable by its outgoing probability form, or by the leaf variable at a terminal vertex. The total on the head side is $m_e+K_e$. If the prescribed side is the tail, use $n-m_e-K_e$ instead. In either case the operation is a constant times a positive dilation times $D_{q_e}$. Unused variables may be discarded. All substitutions preserve the upper half-plane, proving stability.

For the Lorentzian assertion, multiplying coefficients in one variable by a positive log-concave sequence $w_k$ preserves the support. In each quadratic coordinate derivative, suppose the chosen variable was differentiated $l$ times. Its Hessian changes by an overall factor $w_l$, a diagonal congruence scaling the chosen index by $w_{l+1}/w_l$, and subtraction from the corresponding diagonal entry because $w_{l+2}/w_l\le(w_{l+1}/w_l)^2$. Thus the positive index cannot increase. The support and Hessian criterion \cite[Theorem 2.25]{BH} applies, with degrees zero and one immediate. Shifts and reversal preserve log-concavity. Multiplication by the starting forms preserves Lorentzianity \cite[Corollary 2.32]{BH}. This proves the claimed equivalence.

\subsection{Counting by the same orientation}\label{sec:count}
At a vertex with incoming counts $k_e$ the local polynomial is
\[
 \prod_{i\text{ starting here}} L_i(y)
 \prod_{e\text{ entering here}} L_e(y)^{k_e},
\]
in outgoing variables. Its coefficient at the prescribed outgoing counts is the transition probability. At a leaf record the total of arrivals and singletons. Multiply these local tables and the desired edge weights, sum over $0\le k_e\le n$, then restore the original row sums. This sum can be evaluated from the leaves of the underlying undirected tree, storing one table indexed by the connecting count. The direction chosen for summation is immaterial.

For maximum degree $\Delta$ each table and its construction cost $(n+1)^{O(\Delta)}$ operations. Tracking scores replaces scalars by coefficient arrays and multiplication by convolution. Negative scores may be shifted. A common denominator for all terms divides the product of the denominators of all listed transition probabilities raised to $n$, times the product of the denominators of the local weights and the normalization factors. This has polynomial bit length. The number of summands, including expansions of powers, has polynomial logarithm. These estimates apply to intermediate tables as well. They prove Theorem~\ref{th:rank}.

On a square matrix the zero bin of the sum of leaf collisions is the permanent. Arbitrary matrices satisfy the split test on a star, where the central table can be exponential. Bounded degree is essential to the stated running time. The conditions differ from the matrix rank-width hypothesis for permanents in \cite[Theorem 3.1]{Anwar}, which cuts rows and columns with the same index set. Here the tree is on columns and we retain every local occupation score.

For example $A_{ij}=\ind_{\{j\le i\}}$ has rank $n$. On a binary tree splitting off the last leaf of each prefix, the crossing rows agree within the prefix. For $n=48$, the $48!$ choices occupy 800 distinct collision levels. The first two masses are $1$ and $281474976710607$. Indeed for a single collision the repeated column $i$ and missing column $j$ satisfy $i<j$. Choosing the successive rows from the multiset of columns gives $2^{j-i-1}$ assignments. Summing gives $2^n-n-1$.

\subsection{Signed rows and higher ranks}\label{sec:signed}
There is a linear algebra version that needs neither positivity nor a normalization by row sums. Locate each row $i$ at an arbitrary vertex $o_i$. For a directed edge $u\to v$ let $S_{uv}$ be the leaves beyond that edge and put
\[
 r_{uv}=\rank A[\{i:o_i\text{ is on the }u\text{ side}\},S_{uv}],\qquad
 R=\max_{\{u,v\}}(r_{uv}+r_{vu}).
\]
\begin{thm}\label{th:signed}
Given the tree and row locations, signed rational rows and arbitrary rational edge tables can be contracted in $(n+1)^{O(\Delta R)}$ times a polynomial in input length and histogram range. In the orientation of Lemma~\ref{lem:orient}, taking $o_i$ at the source of $T_i$ gives $R\le1$. The latter assertion also holds for signed rows satisfying \eqref{eq:rank}, with support defined by nonzero entries.
\end{thm}
\begin{proof}
Use a basis of restricted rows in each directed edge space. A basis vector arriving along $u\to v$ restricts on every onward branch $v\to w$, $w\ne u$, to an element of that branch space. Indeed the original rows used in it all start on the $v$ side of the new cut. Expand each restriction in the new basis. At a leaf read the remaining entry times the leaf variable. A row at its starting vertex is treated by the same rule on all incident branches, including its own entry if the vertex is a leaf.

This substitution expands an original form exactly, by restriction to disjoint sets. Each passage goes forward along a simple path, as an immediate reversal is excluded and the graph is a tree. All incoming factors of one basis type can therefore be represented by a power of the same linear form. At a vertex multiply these powers and the forms starting there, then extract the coefficient of the outgoing exponent vectors. The directed dependencies are acyclic, and summing the products of local coefficients is the distributive expansion of the original product.

For an edge mark on the $v$ side use the number of origins on that side, plus the total exponents on $u\to v$, minus those on $v\to u$. This is the number of endpoints there in every term, by conservation along paths. Local tables therefore apply before summation even when contributions cancel. Each edge carries at most $R$ indices in $\{0,\ldots,n\}$. The same tree summation proves the bound. Rational coordinates have polynomial bit size by minors, and a term uses at most $n$ passages per edge, giving the common-denominator bound as before.

Under \eqref{eq:rank}, proportional nonzero restrictions still have the same support for signed rows. Lemma~\ref{lem:orient} therefore applies. The ranks in the direction of an arrow are at most one, and those against it are zero.
\end{proof}

For example a signed matrix can have a zero row sum and a nonzero permanent. In this case no division by the row sum is available. The directed spaces carry the restricted row itself.

\subsection{A lower bound without a rank assumption}\label{sec:lower}
Take arbitrary row probability vectors $A_i$ on $m$ letters with average $\mu$, omitting zero-mass letters. Let $W(a)\ge0$ be a weight on occupation vectors of sum $n\ge2$. Write $Z_A$ for the expectation of $W$ under independent choices with these rows, and $Z_\mu$ for the expectation under $n$ identical rows $\mu$. Suppose $Z_\mu>0$. Form
\[
 G(z)=\frac1{Z_\mu}\sum_{|a|=n}\binom na W(a)\mu^a z^a,
 \qquad h_i=(A_{ij}/\mu_j-1)_{j=1}^m .
\]

\begin{thm}\label{th:lower}
If $G$ is Lorentzian and $h_i\cdot\nabla G(\mathbf1)=0$ for every $i$, then $Z_A\ge Z_\mu$. Equality holds precisely when
\[
   h_i\in\ker\nabla^2G(\mathbf1)\qquad(1\le i\le n).
\]
In particular for uniform mean $\mu$, any leaf-transitive system of positive log-concave tree penalties has its minimum at identical uniform rows. The minimizer is unique if every singleton penalty is strictly log-concave.
\end{thm}
\begin{proof}
Put $B_{ij}=A_{ij}/(n\mu_j)$, so $B^\top\mathbf1=\mathbf1$. The Lorentzian polynomial $H(t)=G(B^\top t)$ has value one and every first derivative equal to one at $\mathbf1$. Expanding the coefficient of $t_1\cdots t_n$ gives
\[
 [t_1\cdots t_n]H=\frac{n!}{n^n}\frac{Z_A}{Z_\mu}.
\]
The Lorentzian van der Waerden theorem with its uniqueness statement \cite[Theorem 1.4]{GL} gives the bound, with equality precisely at $H(t)=(\sum_i t_i/n)^n$. This use of substitution is the product-factor case of coefficient pairing discussed in \cite[Corollary 4.7]{Sra}.

If equality holds, evaluation along $t=\mathbf1+s(ne_i-\mathbf1)$ makes $G(\mathbf1+s h_i)$ constant. In particular $h_i$ has zero Hessian square. It is Hessian-orthogonal to $\mathbf1$ by the gradient hypothesis and Euler's identity. Since $\mathbf1$ has positive square and the positive index is one, $h_i$ is in the Hessian kernel.

For the converse recall the kernel argument of \cite[Lemma 2.15]{BH}. At $\mathbf1$, for a Lorentzian polynomial $F$ of degree $r>2$ let $M$ be its Hessian and $M_j$ those of its first partials. Then
\[
 \sum_j M_j=(r-2)M,\qquad \mathbf1^\top M_j=(r-2)e_j^\top M.
\]
If $Mh=0$, then $h^\top M_jh\le0$ for all $j$, since every nonzero derivative has positive square on $\mathbf1$. Their sum vanishes, so $M_j h=0$ for all $j$. Induction down to quadratics gives $\partial_h F=0$ identically. Thus each $h_i$ in the asserted kernel generates a translation of $G$. Since $B^\top t=(\sum_i t_i)\mathbf1/n+\sum_i t_i h_i/n$, this proves equality.

In the transitive case $\nabla G(\mathbf1)=n\mu$ by symmetry. Theorem~\ref{th:rank} with identical rows gives Lorentzianity. For uniqueness one may apply the singleton penalties last. On every quadratic derivative of the preceding polynomial, which has full support, their combined action is positive diagonal congruence and scaling followed by subtraction of a positive definite diagonal matrix, as in Section~\ref{sec:rank}. Hence the second largest eigenvalue becomes strictly negative and the largest stays positive by positivity of entries. Every such Hessian is invertible. The kernel argument gives $\ker\nabla^2G(\mathbf1)=0$.
\end{proof}

For the ordinary collision score $C=\sum_j\binom{N_j}2$ this gives, for every row-stochastic $n$ by $m$ matrix with column sums $n/m$,
\begin{equation}\label{eq:soft}
 \E_A q^C\ \ge\ \frac{n!}{m^n}[z^n]
       \left(\sum_{k=0}^n q^{\pair k}\frac{z^k}{k!}\right)^m,
       \qquad 0\le q\le1 .
\end{equation}
The bound is sharp at every $q$. For $0<q<1$ equality forces the uniform matrix. At $q=0$ use continuity. For $m\ge n$ the right side is $(m)_n/m^n$ and equality is again unique since $G$ is then proportional to $e_n$, whose Hessian at $\mathbf1$ has zero diagonal and constant positive off-diagonal. For $m=n$ this endpoint is the classical permanent inequality. The comparison concerns the generating function on $[0,1]$, and makes no coefficientwise comparison of two probability laws.

\section{Which pair energies give stable counts?}\label{sec:metric}

On a finite alphabet let $h_{ij}=h_{ji}$ be real, with finite diagonal entries. For $n\ge2$ and $w_i>0$ define
\[
 Z_{n,\beta}(z)=\sum_x\prod_{u=1}^n w_{x_u}z_{x_u}
 \exp\left(-\beta\sum_{u<v}h_{x_u x_v}\right),\qquad
 D_{ij}=\tfrac12(h_{ii}+h_{jj})-h_{ij}.
\]
Here we allow repeated letters. A tree pseudometric is path length on a tree with nonnegative edge lengths, allowing labels to coincide.

\begin{thm}\label{th:metric}
For any one fixed $n\ge2$, stability of $Z_{n,\beta}$ for every $\beta>0$ is equivalent to $D$ being a tree pseudometric. In this case stability holds at every particle number. Necessity already follows from stability along an unbounded sequence of inverse temperatures.
\end{thm}
\begin{proof}
Absorb the diagonal terms into the weights, leaving $\exp(\beta\sum_{u<v}D_{x_u x_v})$. A tree edge of length $\ell$ contributes $\ell k(n-k)$ to this sum of distances when $k$ letters fall on one side. Its factor is a positive dilation to the power $k$ times $(e^{-2\beta\ell})^{\pair k}$. Identical rows satisfy every split test. Internal labels can be placed on leaves at distance zero. This proves sufficiency.

For necessity, differentiate $n-2$ times in any fixed letter. The resulting quadratic has matrix positively diagonally congruent, up to a positive scalar, to $M_{ij}=e^{\beta D_{ij}}$. Indeed the fixed letters contribute only individual weights. A stable quadratic with positive coefficients has at most one positive eigenvalue, by taking the discriminant along a positive direction. This applies on every principal submatrix. The two by two minors give $D_{ij}\ge0$. For three distinct labels the determinant must be nonnegative. Writing $r,s,t$ for their distances, it is
\[
 1+2e^{\beta(r+s+t)}-e^{2\beta r}-e^{2\beta s}-e^{2\beta t}.
\]
The triangle inequalities follow as $\beta\to\infty$. Identify zero-distance labels, which have identical distances to every other label.

On four remaining labels suppose one pairing sum, say $D_{12}+D_{34}=M_*$, is uniquely largest. The product of the two transpositions gives $+e^{2\beta M_*}$ in the determinant. Every negative term is smaller in exponential order. A single transposition uses twice one distance, and a four-cycle uses the sum of two different pairing sums. The determinant would be positive, although it must be nonpositive. Thus the maximum pairing sum occurs at least twice. Buneman's four-point theorem \cite[Theorem 2]{Bun} completes the proof.
\end{proof}

The spectral criterion for tree distances in Br\"and\'en and Huh \cite[Lemma 3.21]{BH} concerns a zero-diagonal matrix, with a linearity space for the off-diagonal data. The diagonal of $M$ here is one. Repetitions enforce the triangle inequalities. The construction also proves full real stability in every degree via the tree, avoiding an inference from Lorentzianity to stability.

\section{Counting valuations at every precision}\label{sec:arithmetic}
Choose $n$ independent infinite words with uniform letters in an alphabet of size $p\ge2$. Let $L_{ij}$ be the length of their common prefix and write
\[
  F_n(t)=\E t^{\sum_{i<j} L_{ij}},\qquad
  B_m=\pair{m},\qquad F_0=F_1=1 .
\]
For prime $p$ the exponent is $v_p(\prod_{i<j}(X_i-X_j))$ for independent Haar points of $\mathbb Z_p$, with digits read from the units place. This is the local zeta integral of the Vandermonde polynomial. Its recursion is the equal-charge specialization of the residue-class decomposition in Sinclair \cite[Theorem 4.5]{Sin}. We give the denominator and bit bounds to make the counting procedure explicit.

\begin{thm}\label{th:adic}
In polynomial bit time in $n$ and $\log p$ one can compute an integer polynomial $P_n$ of degree at most $\deg D_n=O(n^3)$ such that
\[
 F_n(t)=\frac{P_n(t)}{D_n(t)},\qquad
 D_n(t)=\prod_{m=2}^n(p^{m-1}-t^{B_m})^{\lfloor n/m\rfloor}.
\]
For prime $p$, let $A_k$ count ordered tuples modulo $p^{k+1}$ with Vandermonde valuation $k$, and $H_k$ count ordered tuples modulo $p^k$ with Vandermonde divisible by $p^k$. For any $M\ge2$, both counts modulo $M$ are computable in time polynomial in $n,\log p,\log(k+2),\log M$, including when $p\mid M$.
\end{thm}
\begin{proof}
Separate the first letters and remove the case where all letters coincide. For $n\ge2$,
\begin{equation}\label{eq:rec}
 (p^{n-1}-t^{B_n})F_n(t)
  =\sum_{\pi:\,|\pi|\ge2}
   \frac{(p)_{|\pi|}}{p}
   \prod_{C\in\pi} t^{B_{|C|}}F_{|C|}(t).
\end{equation}
The sum ranges over set partitions of the $n$ labels and $(p)_j=p(p-1)\cdots(p-j+1)$. A cluster of size $m$ formed at the first letter contributes exactly $B_m$ pairs. The factors $(p)_j/p$ are integral. The product of the child denominators divides $D_n/(p^{n-1}-t^{B_n})$, since $\sum_C\lfloor |C|/m\rfloor\le\lfloor n/m\rfloor$. Also $\sum_C B_{|C|}\le B_n$. This proves the numerator assertion by induction.

Compute the right side by the recurrence for partitions into $j$ blocks of $r$ labels. Start with $T_{0,0}=1$ and zero for impossible indices. The block containing the first label gives
\[
 T_{r,j}=\sum_{m=1}^{\min(r,n-1)}
     \binom{r-1}{m-1} t^{B_m} F_m T_{r-m,j-1}.
\]
Then sum $(p)_j T_{n,j}/p$ for $2\le j\le n$. The denominator for $T_{r,j}$ may use the factors of $D_r$ with index below $n$. Its numerator degree is at most the denominator degree plus $B_r$. The series have nonnegative coefficients with sum at most $r^r$ for $r\ge1$, by evaluation at one. Multiplying by the denominator therefore bounds numerator heights by $r^r$ times its coefficient $\ell^1$ norm. That norm is at most $\prod_{m=2}^r(p^{m-1}+1)^{\lfloor r/m\rfloor}$. Padding the denominators term by term uses powers of these same factors and preserves polynomial bit complexity.

The two generating functions are
\[
 A(X)=p^n F_n(p^n X),\qquad \sum_{k\ge0} H_k X^k=\frac{1-XA(X)}{1-p^nX}.
\]
In fact a valuation $k$ is decided by $k+1$ digits, and $H_{k+1}=p^nH_k-A_k$ with $H_0=1$. Divide $D_n(p^nX)$ by $D_n(0)$. Each resulting factor is $1-p^{nB_m-m+1}X^{B_m}$ and is integral. The corresponding numerator is integral as the product of this denominator with the integer series. Perform the division over the integers before reducing modulo $M$. A denominator with constant term one gives a monic recurrence after the numerator ends. Binary powering of its companion matrix proves the claim. One can also halve the index by the Bostan--Mori algorithm \cite{BM}. Multiply numerator and denominator by the denominator at $-X$, then retain the required parity in the numerator and substitute $X^2\mapsto X$ in both resulting series. The even denominator retains constant term one.
\end{proof}

For example at $p=3$, $n=10$, $k=10^{36}+17$ and $M=3^7\cdot1000000007$, the denominator degree before cancellation is 191. The two methods give
\[
 A_k\equiv197246417922,\qquad H_k\equiv1704631426506\pmod M .
\]
For a finite depth $h$ all levels can be computed directly. If $G_{n,h}$ sums the weights of the labelled words, then $G_{n,0}=1$ and
\[
  G_{n,h}=n![x^n]\left(\sum_{k=0}^n t^{B_k}G_{k,h-1}\frac{x^k}{k!}\right)^p .
\]
The degree in $t$ is at most $hB_n$ and the total mass is $p^{hn}$. Truncate at degree $n$ in $x$ during binary powering. With $p=2$, $h=24$, $n=16$, the calculation gives 2730 nonempty bins between 88 and 2880. The lower endpoint equals $2\binom82+4\binom42+8\binom22$ by balancing at each level. The first $h$ coefficients of $p^{-hn}G_{n,h}$ agree with $F_n$, since an unresolved pair has already contributed at least $h$.

\section{Occupations in a hierarchical gas}\label{sec:gas}
Let $(\Omega,\mu)$ be a probability space, and take nested finite measurable partitions. For each part $D$ assign a nonnegative finite $\lambda_D$. Reweight $\mu^{\otimes n}$ by
\[
    \exp\left(-\sum_D\lambda_D\pair{N_D}\right)
\]
and normalize, assuming positive total mass. The sum may extend over countably many levels. An external field can be incorporated into $\mu$.

\begin{thm}\label{th:bern}
For every finite measurable partition $(B_1,\ldots,B_s)$, the joint generating polynomial $\E\prod_i z_i^{N_{B_i}}$ is stable. After polarization the occupation law is strongly Rayleigh. For any measurable $B$ there are numbers $p_1,\ldots,p_n$ in $[0,1]$ for which
\[
   N_B\ \stackrel{\rm law}{=}\ \sum_{i=1}^n Y_i,\qquad
   Y_i\ \text{independent},\quad \PP(Y_i=1)=p_i .
\]
The parameters may depend on $B$.
\end{thm}
\begin{proof}
Cut the hierarchy off at a finite level. Refine its terminal parts by intersecting them with each $B_i$, which assigns each intersection a separate leaf. Drop null leaves. Apply \eqref{eq:pa} with identical rows of leaf masses. Identify variables belonging to the same $B_i$. Dominated convergence gives coefficientwise convergence as the cutoff increases, and the normalized limit is nonzero at $\mathbf1$. Hurwitz's theorem gives stability. Polarization gives the strongly Rayleigh law in the usual multiaffine sense \cite{BBL}. Specializing the complement of $B$ to one gives a real-rooted polynomial with nonnegative coefficients and value one at one. Its factors have the form $1-p_i+p_i z$, including deterministic and unused factors.
\end{proof}

The refinement by intersections is important for a curved boundary. A partition element can cut through every level of the hierarchy. Negative association for increasing functions of disjoint groups of occupations follows by grouping the polarized variables \cite[Theorem 4.9]{BBL}.

\begin{cor}\label{cor:clt}
For $\sigma^2=\V N_B>0$, both Gaussian approximation bounds in Theorem~\ref{th:surface} hold with $\sigma$ and mean $\E N_B$. If $\sigma\to\infty$ and $1\ll u\ll \sigma$, then
\[
 \log\PP\big(\pm(N_B-\E N_B)\ge u\sigma\big)=-(1+o(1))u^2/2 .
\]
For any bounded real measurable $f$, the Kolmogorov error for the standardized statistic $X_f=\sum_i f(X_i)$ is at most $C\osc(f)/\sqrt{\V X_f}$ when the variance is positive.
\end{cor}
\begin{proof}
The Berry--Esseen bound follows from $\sum_i\E|Y_i-p_i|^3\le\sigma^2$. For the local assertion write $\psi(t)$ for the centered characteristic function. Then
\[
 |\psi(t)|\le \exp(-2\sigma^2\sin^2(t/2)),\qquad
 \log\psi(t)=-\sigma^2t^2/2+O(\sigma^2|t|^3)
\]
for the first bound on $[-\pi,\pi]$ and the expansion near zero. The expansion follows by differentiating each logarithm three times, with a bound $C p_i(1-p_i)$ on a fixed neighborhood. Hence the integral of the absolute difference from $e^{-\sigma^2t^2/2}$ on that neighborhood is bounded by $C\int \sigma^2 |t|^3 e^{-c\sigma^2 t^2}\dd t=O(\sigma^{-2})$ for $\sigma\ge1$. The tails are exponentially small. Fourier inversion proves the estimate.

For real $t$ the analogous centered log moment generating function $K$ has $K''(t)=\sigma^2(1+O(|t|))$ near zero. For the upper tail solve $K'(t)=u\sigma$, so $t=(u/\sigma)(1+O(u/\sigma))$. Exponential tilting leaves the variables independent Bernoulli. In the tilted law the interval from the new mean to one new standard deviation above it has mass bounded below by Berry--Esseen. Undoing the tilt costs $t u\sigma-K(t)+O(t\sigma)=u^2/2+o(u^2)$ in the negative logarithm. The exponential upper bound has the same leading term. Use the complementary count for the other sign.

Finally shift and rescale $f$ to take values in $[0,1]$, and approximate by $\lfloor mf\rfloor/m$. The generating polynomial of the integer sum is zero-free for $0<|\arg z|<\pi/m$, since all powers $z^k$, $0\le k\le m$, rotate simultaneously into the upper half-plane and the joint polynomial is homogeneous. Remove any deterministic power of $z$. The sector bound of Michelen and Sahasrabudhe \cite[Theorem 1.4]{MS} gives the claim on taking $m\to\infty$, since the variances converge and the Gaussian distribution function is continuous.
\end{proof}

\section{Sharp number variance}\label{sec:haar}
For the homogeneous dyadic model \eqref{eq:law} put
\[
 m_j=n b^{-j},\qquad V_j=\V N_D\quad(D\in\D_j),\qquad V_0=0 .
\]
Tree symmetry defines $V_j$ independently of the chosen cube and gives mean $m_j$. More generally $\E X_f=n\int f$ by uniform one-point marginals. Write
$\rho(x)=\{x\}(1-\{x\})$, where $\{x\}$ denotes the fractional part.

\begin{lem}\label{lem:round}
For any $j\ge1$,
\[
 \rho(m_j)\le V_j\le m_j,\qquad
 V_j\le \sum_{r\ge1}r^2 e^{-\lambda_j(r-1)} .
\]
If $\lambda_j\ge1$, uniformly in the other levels,
\begin{equation}\label{eq:round}
 0\le V_j-\rho(m_j)\le C e^{-\lambda_j/2}.
\end{equation}
\end{lem}
\begin{proof}
The first lower bound follows by taking expectations in $(X-k)(X-k-1)\ge0$ for integer $X$ and $k=\lfloor\E X\rfloor$. The Bernoulli representation gives the upper bound $m_j$.

Remove just the penalty on $D$. Theorem~\ref{th:bern} applies to this modified tree. The coefficients of its count polynomial are log-concave with interval support by Newton's inequalities. Restoring the penalty shows that $p_k=\PP(N_D=k)$ satisfies
\begin{equation}\label{eq:slc}
 p_{k-1}p_{k+1}\le q p_k^2,\qquad q=e^{-\lambda_j}.
\end{equation}
Consequently $p_kp_{k+r}\le q^{r-1}p_{k+1}p_{k+r-1}$ for $r\ge2$. Use the variance identity for two independent copies and bound $\sum_k p_kp_{k+r}\le q^{r-1}$. This proves the series estimate.

For \eqref{eq:round}, take a mode $a$. Then $p_{a\pm r}\le p_a q^{\pair r}$, and the smaller neighbor has mass at most $p_a\sqrt q$. Keep the mode and its larger neighbor, moving all remaining mass to the mode. For $q\le e^{-1}$ the first two moments about $a$ change by at most $C\sqrt q$. Both centered first moments about $a$ are bounded, so the variances change by the same order. A law on two consecutive integers has variance $\rho$ of its mean, and $\rho$ is 1-Lipschitz.
\end{proof}

Let $E_j f$ be the cube average of $f$ at level $j$ and put $\Delta_j f=E_j f-E_{j-1}f$. The variance is diagonal in these differences.

\begin{prop}\label{prop:haar}
For $f\in L^2([0,1)^d)$,
\begin{equation}\label{eq:haar}
 \V X_f=\frac b{b-1}\sum_{j\ge1} b^j v_j\|\Delta_j f\|_2^2,
 \qquad v_j= V_j-b^{-2}V_{j-1}\ge0 .
\end{equation}
If $\lambda_*=\inf_j\lambda_j>0$, then
\[
 b^j v_j\le C_{\lambda_*}\min(b^j,n),\qquad
 b^j v_j\ge n/4\quad\text{when }m_j\le1/4.
\]
\end{prop}
\begin{proof}
Conditional on all counts through level $j-1$, the child counts within each parent are exchangeable with mean the parent count divided by $b$. The subconfigurations of different parents are conditionally independent for count statistics. Indeed the upper-level energy is then fixed, and the remaining energy and product measure factor by parent, with the multinomial assignment of labels immaterial. This holds first for finite depth and passes to the limit.

The expected conditional variance of one child is $v_j$ by total variance. The expected conditional covariance of two different siblings is $-v_j/(b-1)$, since their sum over the whole family is fixed. As the child values of $\Delta_j f$ sum to zero within each parent, the variance of $X_{\Delta_j f}$ is the $j$th summand in \eqref{eq:haar}. These are orthogonal martingale differences. The $L^2$ passage follows from $\E |X_g|^2\le n^2\|g\|_2^2$. Lemma~\ref{lem:round} gives the upper estimate and, for $m_j\le1/4$,
\[
 v_j\ge m_j(1-m_j)-b^{-2}m_{j-1}
       =m_j(1-m_j-1/b)\ge m_j/4 .
\]
\end{proof}

\subsection{Boundary geometry}
Define $D_j(f)=\|f-E_j f\|_2^2$. Orthogonality gives $\|\Delta_j f\|_2^2=D_{j-1}(f)-D_j(f)$. For an indicator, $D_j$ sums $|Q|\theta_Q(1-\theta_Q)$ over $Q\in\D_j$, where $\theta_Q=|Q\cap U|/|Q|$.

\begin{lem}\label{lem:geo}
For $d\ge2$ and $U$ as in Theorem~\ref{th:surface}, let $W$ be a translate of $rU$ inside the unit cube. With $h=2^{-j}$ one has
\[
 D_j(\ind_W)\le C\min(r^d,r^{d-1}h),\qquad
 D_j(\ind_W)\ge c r^{d-1} h\quad (h\le c_0 r),
\]
with constants depending only on the original domain.
\end{lem}
\begin{proof}
The upper bound follows from the volume of a $\sqrt d\,h$ neighborhood of the boundary when $h\le r$, using finitely many Lipschitz charts. The volume bound always holds. For the lower estimate, work in the original coordinates on an arbitrarily translated grid with spacing $\delta=h/r$. The boundary contains a graph patch $x_d=g(x')$ with $0<c_1\le \partial_1g\le c_2<1$ and bounded gradient. To see this, maximize a linear functional with normal proportional to $(-1/2,0,\ldots,0,1)$ on the closure and shrink the resulting chart.

Take horizontal grid boxes of side $\delta$ inside a fixed smaller patch. Along the middle half of the first coordinate, with the other coordinates at the center, the graph covers a vertical interval of length at least $c_1\delta/2$. Some point of it is at distance at least $c_1\delta/8$ from every horizontal grid plane. It is also at distance at least $\delta/4$ from the vertical faces. A small ball of radius proportional to $\delta$ about this point lies inside one grid cube. The Lipschitz bound gives a positive volume fraction on either side of the graph there. Distinct base boxes give distinct cubes and there are at least $c\delta^{1-d}$ of them. Rescaling proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:surface}]
Choose $J$ minimal with $nb^{-J}\le1/4$, so $2^{-J}\asymp n^{-1/d}$. By Proposition~\ref{prop:haar} the variance is bounded below by a constant times $nD_J(\ind_W)$. For $rn^{1/d}$ sufficiently large this gives the desired lower bound, uniformly over the translation. For the upper bound use
\[
 \V N_W\le C\left(r^{d-1}\sum_{j=1}^J 2^{(d-1)j}+nD_J(\ind_W)\right)
 \le C'(nr^d)^{1-1/d}.
\]
The upper estimate uses only the linear boundary neighborhood bound. The local and distributional estimates follow from Corollary~\ref{cor:clt}.
\end{proof}

\subsection{Joint fluctuations and local probabilities}\label{sec:joint}

Write $Y=(N_{U_i})_{i=1}^s$, $\mu=\E Y$, $\Sigma=\co(Y,Y)$ for its covariance matrix and $M=n^{1-1/d}$. The Gaussian approximation below uses $\Sigma$ at the same $n$ as the counts. This matters because the profile in Section~\ref{sec:phase} need not converge.

\begin{thm}\label{th:joint}
For any fixed family of domains as in Theorem~\ref{th:surface}, the bounded Lipschitz distance between the laws of $(Y-\mu)/\sqrt M$ and $\NN(0,\Sigma/M)$ tends to zero. More generally this holds for arbitrary measurable regions and any $M\to\infty$ such that all count variances are $O(M)$.

If the domains satisfy
$\mathcal H^{d-1}(\partial U_i\cap\partial U_j)=0$ for $i\ne j$, then $\Sigma_{ij}=o(M)$ off the diagonal. The individually standardized counts converge jointly to independent standard normals. With $g_\Sigma$ the density of $\NN(0,\Sigma)$, we have
\[
 \sup_{k\in\mathbb Z^s}(\det\Sigma)^{1/2}
 \big|\PP(Y=k)-g_\Sigma(k-\mu)\big|=O(M^{-1/2}).
\]
All these conclusions for domains hold for a common dilation by $r$ and translation into the cube, with $M=(nr^d)^{1-1/d}\to\infty$.
\end{thm}
\begin{proof}
Along any subsequence where $\Sigma/M$ converges, use Corollary~\ref{cor:clt} on $f=\sum a_i\ind_{U_i}$ for every fixed vector $a$. A direction with limiting variance zero converges to zero in $L^2$. Cram\'er--Wold and compactness of the normalized covariance matrices prove the first assertion, including singular limits. This is the projection argument for stable polynomials of \cite{GLP,MS} applied after refinement.

Work in the original coordinates of the domains, with mesh $h=2^{-j}/r$. For two indicators a product of their level differences can be nonzero only in a parent meeting both boundaries. The volume of these parents in the original coordinates is $o(h)$ as $h\downarrow0$, uniformly in grid translation. Indeed the relevant part of the first surface lies in a shrinking neighborhood of the second and has area tending to zero. In each of finitely many Lipschitz charts, the projected base of the tube lies in a shrinking neighborhood of the projected intersection and its vertical thickness is $O(h)$. Thus the mixed inner product in~\eqref{eq:haar} is $o(r^dh)$, bounded at every scale by $C r^d\min(1,h)$. Split at $2^j\asymp n^{1/d}$ as in the surface estimate. Levels more than $K$ steps away contribute $O(M(2^{-K}+2^{-(d-1)K}))$ by geometric summation, and each remaining level contributes $o(M)$. This proves the covariance assertion. In particular all eigenvalues of $\Sigma$ are comparable to $M$.

For the local assertion we need damping throughout $[-\pi,\pi]^s$. Choose on each boundary a patch as in Lemma~\ref{lem:geo} avoiding all other boundaries. Such a patch exists since the admissible slopes form an open patch and the intersections are closed and surface-null. At the first level $J$ with $m=n b^{-J}\le 1/64$, that construction gives $H_i\asymp M$ distinct cubes per patch where both fractions exceed a fixed $c>0$. The other indicators are constant on each cube. Also $m>1/(64b)$.

With probability $1-O(e^{-c'M})$, each patch has at least $H_i m/4$ cubes containing just one particle. Indeed the total in the selected cubes has mean $H_i m$ and a Bernoulli sum law, so the chance of less than half the mean is exponentially small. Write $D_Q=(N_Q-1)_+$. The Bernoulli representation gives $\E\binom{N_Q}k\le m^k/k!$, whence
\[
 \E 2^{D_Q}\le1+\sum_{k\ge2}2^k m^k/k!\le1+3m^2 .
\]
Negative association bounds the exponential moment of the sum by the product. Thus $\PP(\sum D_Q>H_i m/8)\le\exp(H_i(3m^2-m\log2/8))$. The exponent is bounded above by $-cH_i$. At most $2\sum D_Q$ particles are in nonsingleton occupied cubes.

Condition on the counts at that level. Each singleton has a uniform independent location in its cube and contributes a Bernoulli variable to just one varying coordinate. The remaining conditional characteristic function has modulus at most one. It follows that for $t\in[-\pi,\pi]^s$,
\[
 |\E e^{it\cdot(Y-\mu)}|\le e^{-cM|t|^2}+C e^{-cM}.
\]
Near zero, for each unit vector $a$, the centered log moment generating function $K_a(z)$ of $a\cdot Y$ is analytic on a fixed disk. Indeed the phases on the atoms of the common refinement lie in an arc of length less than $\pi$, so homogeneity and stability exclude zeros. H\"older's inequality and the individual Bernoulli products give $\Re K_a(z)\le CM$ on a smaller fixed disk, since a centered Bernoulli logarithm at bounded real argument is bounded by a constant times its variance. Borel--Carath\'eodory and Cauchy's estimate give
$K_a(z)=z^2a^\top\Sigma a/2+O(M|z|^3)$ uniformly. The integral error near zero is therefore bounded by
$C\int_{\R^s} M|t|^3 e^{-cM|t|^2}\dd t=O(M^{-(s+1)/2})$.
The rest is exponentially small by the preceding bound. Lattice inversion proves the result.
\end{proof}

\subsection{Linear statistics and one dimension}
For an interval in dimension one, the same argument gives $O(1+\log(1+n|U|))$ for the variance. Indeed only a bounded number of cells meet the endpoints at any scale, and the levels with $2^{-j}\ge |U|$ contribute $O(1)$ in total. For $L$-Lipschitz $f$, the bound $\|\Delta_j f\|_2^2\le C_d L^2 4^{-j}$ gives
\[
 \V X_f\le C_{\lambda_*,d} L^2
 \begin{cases}
 1 & d=1,\\
 1+\log n & d=2,\\
 n^{1-2/d} & d\ge3 .
 \end{cases}
\]
The final order agrees with \cite[Theorem 5]{GS}. For nonconstant $C^1$ functions it is sharp for every large $n$ when $d\ge3$. On each small cube a first-order expansion with uniform remainder gives
\begin{equation}\label{eq:smooth}
 D_j(f)=\frac{4^{-j}}{12}\int|\nabla f|^2+o(4^{-j}).
\end{equation}
Use the lower estimate $c nD_J(f)$ from the proof above. The standardized statistic therefore satisfies a central limit theorem.

In dimension two the logarithm is necessary even for $f(x)=x_1$. Here $\|\Delta_j f\|_2^2=4^{-j}/4$. If $n=(4^k-1)/3$, then $\{n/4^j\}\in[1/4,1/3]$ for $1\le j\le k$. Thus $\sum_{j=1}^k v_j\ge (1-4^{-2})\sum_{j=1}^k V_j\ge c k$ by the integer lower bound. Formula \eqref{eq:smooth} extends the argument to each nonconstant $C^1$ function, since deleting finitely many levels costs $O(1)$. Corollary~\ref{cor:clt} gives a Gaussian limit along this subsequence.

\section{The variance as a function of scale}\label{sec:phase}

At each level the integer constraint gives a smallest possible variance, namely $\rho(m_j)$. In dimensions above two the interaction strength in the Coulomb model grows with the level. By Lemma~\ref{lem:round}, the variance approaches this minimum uniformly in the number of particles. The fractional part of the mean at each level therefore enters the leading term.

\subsection{A geometric limit}
Let $U$ be a nonempty domain with compact $C^2$ boundary inside the unit cube and outward unit normal $\nu(y)$. Assume that for every $0\ne k\in\mathbb Z^d$ the set where $\nu(y)$ is parallel to $k$ has surface measure zero. Every ball in dimension at least two satisfies this condition. With $V,W$ independent uniform vectors on the unit cube put
\[
 S(U)=\frac12\int_{\partial U}\E\abs{\nu(y)\cdot(V-W)}\dd S(y)>0 .
\]

\begin{lem}\label{lem:surfconst}
With these assumptions, $D_j(\ind_U)=2^{-j}S(U)+o(2^{-j})$.
\end{lem}
\begin{proof}
Set $h=2^{-j}$. The measures of $(y,\{y/h\})$ for surface measure on $\partial U$ converge weakly to surface measure times uniform measure on the torus. For a nonzero Fourier mode $k$ this follows by applying the Riemann--Lebesgue lemma to the pushforward of a continuous surface density by $y\mapsto k\cdot y$. The pushforward is absolutely continuous since off a null set the map is a submersion in local coordinates. Approximation by finite sums of products proves the assertion.

Let $f=\ind_U$. Taking two independent uniform points in the same cube gives
\[
 D_j(f)=\frac12\int_{[0,1)^d}\E\abs{f(x)-f(x+h(V-\{x/h\}))}\dd x .
\]
Only the $\sqrt d\,h$ tube matters. Write $x=y+ht\nu(y)$, $|t|\le\sqrt d$. The Jacobian is $h(1+O(h))$ relative to $\dd S(y)\dd t$. The signed distances divided by $h$ at the two points are
\[
 t,\qquad t+\nu(y)\cdot(V-\{y/h+t\nu(y)\})+O(h).
\]
In the limit the fractional part is uniform, independently of $y,t,V$, by translation invariance of torus measure. The discontinuities of the fractional part and the two zero-distance sets have zero limiting measure. To absorb the uniform $O(h)$ error one may first exclude a fixed $\eps$-neighborhood of the second zero set, then send $\eps$ to zero. The integral in $t$ of the limiting disagreement is $\abs{\nu(y)\cdot(V-W)}$. This proves the formula.
\end{proof}

\subsection{The complete limiting profile}
Write $s_n=n/b^{\lfloor\log_b n\rfloor}$, so $1\le s_n<b$. In the next theorem assume $\lambda_j\ge0$ and $\lambda_j\to\infty$. The finitely many levels with $\lambda_j<1$ still have uniformly bounded variance if the first positive level is later. Indeed every earlier cube is a fixed finite sum of cubes at that later level.

\begin{thm}\label{th:phase}
Suppose $D_j(f)=A2^{-\eta j}+o(2^{-\eta j})$ with $A>0$ and $0<\eta<d$. Put $a=2^{d-\eta}$ and $\theta=1-\eta/d$. Then
\begin{align}
 \frac{\V X_f}{n^\theta}
   &= A(2^\eta-1)\,\mathcal F_{d,\eta}(s_n)+o(1), \label{eq:profile}\\
 \mathcal F_{d,\eta}(s)&=
 \frac b{b-1}\left(1-\frac a{b^2}\right)s^{-\theta}
  \sum_{\ell\in\mathbb Z}a^\ell\rho(s b^{-\ell}).\label{eq:profile2}
\end{align}
The function is positive, continuous, multiplicatively periodic with period $b$, and nonconstant. For bounded $f$ all subsequential limits of $(X_f-\E X_f)/n^{\theta/2}$ are centered normals with variances given by the range of the right side of \eqref{eq:profile} without its error term.
\end{thm}
\begin{proof}
In \eqref{eq:haar} substitute
$\|\Delta_j f\|_2^2=A(2^\eta-1)2^{-\eta j}+o(2^{-\eta j})$.
The error is $o(n^\theta)$ by first excluding a fixed initial segment and using $\sum_{j\ge1}a^j\min(1,nb^{-j})=O(n^\theta)$. Shifting one index in the principal sum yields
\[
 \sum_{j\ge1}a^j v_j=(1-a/b^2)\sum_{j\ge1}a^j V_j .
\]
With $j=\lfloor\log_b n\rfloor+\ell$, division by $n^\theta$ leaves the factor $s_n^{-\theta}a^\ell$. For fixed $\ell$, \eqref{eq:round} allows replacement of $V_j$ by $\rho(s_n b^{-\ell})$ with error tending to zero. Both tails are uniformly summable by comparison with $a^\ell\min(1,b^{1-\ell})$, up to a constant. This proves \eqref{eq:profile2} and continuity. A shift of $\ell$ proves periodicity. Terms with $sb^{-\ell}\in(0,1)$ prove positivity.

On $1<s<b$ the terms with $\ell\ge1$ sum to a quadratic in $s$. At $s=2$ the terms with $\ell\le0$ vanish and the term $\ell=0$ alone grows at least $|s-2|/2$ near $2$. Thus the sum has a strictly positive lower bound on its symmetric second difference divided by $|s-2|$ as $s\to2$. It cannot be a constant times the smooth function $s^\theta$. Here $d\ge2$ is understood. For $d=1$ one can use $s=3/2$ and the terms $\ell\le-1$, leaving the smooth $\ell=0$ term with the positive tail. The last assertion follows by Corollary~\ref{cor:clt}, compactness and the sequences $\lfloor s b^m\rfloor$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=.93\linewidth]{phase.pdf}
\caption{The coefficient $F_3(s)=\mathcal F_{3,1}(s)$ for a ball after dividing out $S(U)$. For $1\le s\le8$ the positive-index sum is $s-s^2/15$. The graph retains $\ell=0,-1,\ldots,-6$ in the remaining sum. The omitted contribution at the sampled points is less than $2.2\cdot10^{-5}$. The marked values use the infinite series.}
\label{fig:phase}
\end{figure}
\begin{proof}[Proof of Theorem~\ref{th:two}]
Apply Lemma~\ref{lem:surfconst} and Theorem~\ref{th:phase} with $\eta=1$. For each integer $1\le s\le b$ the terms with $\ell\le0$ vanish, and the remaining sum is $s-s^2/(2b-1)$. Thus $\mathcal F_{d,1}(s)=s^{1/d}(2b-1-s)/(2b-2)$. The value at $2$ exceeds one since $(2b-2)\log 2>d+\log 2$ for $d\ge3$, which implies $2^{1/d}>1+1/(2b-3)$. This gives the stated limits.
\end{proof}

For nonconstant $C^1$ functions in $d\ge3$, \eqref{eq:smooth} gives a second explicit limiting profile, with $\eta=2$ and $A=\int|\nabla f|^2/12$. It includes the dependence on the scale even for linear functions.

\subsection{A fixed logarithmic interaction}\label{sec:constant}
When $\lambda_j=\lambda>0$ is constant, a one-dimensional Markov chain replaces the rounding calculation. Let $K(m,\cdot)$ be the number in one chosen child of a cube with $m$ particles. In this paragraph $b$ is the number of children. The law is independent of the depth by self-similarity. For $x\ge0$ define
\[
 \nu_x=\lim_{r\to\infty}\delta_{\lfloor xb^r\rfloor}K^r,\qquad
 W_\lambda(x)=\V_{\nu_x} X ,
\]
where $X$ denotes the coordinate on the nonnegative integers.

\begin{prop}\label{prop:chain}
The limits exist in the first Wasserstein distance $W_1$ and have mean $x$. The function $W_\lambda$ is continuous. Equations \eqref{eq:profile} and \eqref{eq:profile2} hold with $W_\lambda$ in place of $\rho$. For each fixed $d,\eta$ in Theorem~\ref{th:phase}, this profile is nonconstant for all sufficiently large fixed $\lambda$.
\end{prop}
\begin{proof}
The probability $K(m,k)$ is proportional to $u_k v_{m-k}$ where $u$ is the sequence of partition functions on the child divided by particle factorials, including the child penalty, and $v$ is the convolution of $b-1$ copies of $u$. Common geometric factors disappear. Both sequences are positive and log-concave. At finite depth start with $1/k!$, convolve the child sequences and multiply at a node by $e^{-\lambda\pair k}$. Each operation preserves log-concavity. For convolution this follows by multiplying the lower triangular Toeplitz matrices, whose two-row minors are nonnegative by decreasing successive ratios. Take the depth limit coefficientwise with the uniform branch probabilities included.

The ratio $K(m+1,k)/K(m,k)$ is proportional to $v_{m+1-k}/v_{m-k}$ and is nondecreasing in $k$, with an extra point at $m+1$. Thus the laws are stochastically ordered. Coupling by quantiles and using the means gives
\[
 W_1(K(m,\cdot),K(m',\cdot))=|m-m'|/b .
\]
Successive approximations to $\nu_x$ differ by at most $C_\lambda b^{-r}$ in $W_1$. Indeed the first transition from $\lfloor xb^{r+1}\rfloor$ has bounded variance by Lemma~\ref{lem:round} and mean within one of $\lfloor xb^r\rfloor$. The remaining $r$ steps contract. The same argument for two initial means gives $W_1(\nu_x,\nu_y)\le|x-y|$.

All approximating laws for $r\ge1$ are single cube counts. The mode estimate from \eqref{eq:slc} gives uniform bounds on every fixed centered moment, so second moments converge locally uniformly and $W_\lambda$ is continuous. Moreover
\[
 \rho(x)\le W_\lambda(x)\le\min(x,C_\lambda),\qquad
 0\le W_\lambda(x)-\rho(x)\le C e^{-\lambda/2}\quad(\lambda\ge1).
\]
For $x=nb^{-j}$ the $j$th approximation is exactly the level $j$ count. The proof of \eqref{eq:profile} now uses locally uniform convergence on fixed central levels and the same summable tails. For $\lambda\to\infty$ convergence of the profiles to \eqref{eq:profile2} is uniform on $[1,b]$, by the tail bound uniform for $\lambda\ge1$ and the last display. This proves the assertion.
\end{proof}

\subsection*{Open question}
For the two-dimensional logarithmic model and a disk, is the variance profile nonconstant at every fixed $\lambda>0$? Proposition~\ref{prop:chain} reduces this to the variance of one explicitly specified chain.

\end{document}